\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\date{}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\definecolor{accent}{RGB}{151,57,19}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Torsion in finite product lattices of shifted integers},pdfauthor={Rui Hao}}
\author{Rui Hao}
\newcommand{\GG}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\lcm}{\operatorname{lcm}}
\dedicatory{\upshape This is the twenty-second paper in the series \emph{Complex Geometry of Integers}.}
\title[Torsion in finite product lattices]{Torsion in finite product lattices of shifted integers}
\subjclass[2020]{Primary 11A25, 11N37. Secondary 11N05, 11D79, 20K01}
\keywords{Simultaneous products, prime valuations, torsion, line sums, Smith normal form, prime tuples}
\begin{document}
\begin{abstract}
We study products of vectors $(n+h)_{h\in H}$ with $n$ restricted
to a finite interval. When the shift differences are divisible
by $\operatorname{lcm}(1,\ldots,|H|)$, we reduce the quotient of the
prime valuation lattice by equal-length product ratios to integer
matrices of bounded size for fixed shifts and fixed lower endpoint.
For at most three shifts the quotient is eventually torsion-free.
For four shifts in the proportions $0,1,2,4$, every prescribed
finite abelian group occurs as a direct summand when the scale varies.
We construct the group by three families of line sums and realize the
matrices at primes using an averaged prime-tuple theorem. A second
construction with a variable number of shifts needs only four prime
positions and yields $\gg Y/(\log Y)^4$ copies for almost all dilation
parameters in a specified range. We give a finite example of
a vector outside the product group whose square belongs to it.
\end{abstract}
\maketitle

\section{The representation problem}

Suppose we wish to solve
\[
       \prod_{j=1}^s\frac{n_j+h}{m_j+h}=x_h
                         \qquad(h\in H)
\]
for a positive rational vector $x$, using the same two lists of
integers in every coordinate. The length $s$ may be chosen freely.
A finite interval for the entries creates arithmetic obstructions.
Even if the system is soluble for $x^r$, it can fail for $x$.

\subsection*{Two thresholds for a single target}
Take $H=\{0,96\}$ and $x=(2,1)$. Allow repetitions and restrict
both lists to $[2,Y]\cap\Z$. For which positive integers $r$ can
we represent $x^r=(2^r,1)$? The answer changes at $32$ and $64$.
\[
\begin{array}{c|c|c|c}
  Y & \text{admissible }r & \text{numerator list} & \text{denominator list}\\ \hline
  2\le Y<32  & \text{none} & \text{---} & \text{---}\\
  32\le Y<64 & 2,4,6,\ldots & (16,16) & (2,32)\\
  Y\ge64 & 1,2,3,\ldots & (12,24,64) & (4,48,48)
\end{array}
\]
Each displayed pair of lists realizes the least admissible exponent.
Indeed,
\[
 \left(\frac{16^2}{2\cdot32},\frac{112^2}{98\cdot128}\right)=(4,1),
 \qquad
 \left(\frac{12\cdot24\cdot64}{4\cdot48^2},
       \frac{108\cdot120\cdot160}{100\cdot144^2}\right)=(2,1).
\]
Repeating the lists gives all multiples of that exponent.

To see necessity, write $\delta(n)=v_2(n+96)-v_2(n)$, where $v_2$
counts factors of two. Since $96=3\cdot 2^5$, for $2\le n<64$
we have $\delta(n)=0$ except at $n=32$, where $\delta(32)=2$.
In any representation the sum of $\delta$ over the numerator list
minus its sum over the denominator list must equal $-r$. This
difference is zero for $Y<32$ and even for $Y<64$. Thus the square
becomes representable exactly at $32$, and the target itself at $64$.

\subsection*{The obstruction group}
Let $K\ge2$ and $Y\ge K$ be integers, and let
$H=\{h_1,\ldots,h_k\}$ with $0\le h_1<\cdots<h_k$ and $k\ge2$.
Put $U_n=(n+h_i)_{1\le i\le k}$ and identify positive rational
vectors with their prime valuations. Define
\begin{equation}\label{ambient}
 \begin{split}
 V_H(Y)&=\bigoplus_{i=1}^k\bigoplus_{p\le Y+h_i}\Z e_{i,p},\\
 \Gamma_H(K,Y)&=\langle U_n/U_m:K\le m,n\le Y\rangle,\qquad
 \GG_H(K,Y)=V_H(Y)/\Gamma_H(K,Y),
 \end{split}
\end{equation}
where $p$ runs over primes. We use multiplication for rational
vectors and addition for their valuation vectors and classes.
The order of $[x]$ in $\GG_H(K,Y)$ is the least $r\ge1$ for which
the system with target $x^r$ is soluble, with order infinity if no
such $r$ exists. Thus torsion measures the failure of
$\Gamma_H(K,Y)$ to be saturated in $V_H(Y)$.

Throughout the reduction we assume
\begin{equation}\label{cong}
           D_k=\lcm(1,\ldots,k),\qquad D_k\mid h_i\quad(1\le i\le k).
\end{equation}
If only the differences are divisible by $D_k$, subtract $h_1$ from
all shifts and add it to both endpoints. This preserves \eqref{ambient}.

\begin{theorem}\label{fixed}
For fixed $H,K$ satisfying \eqref{cong}, the groups $\GG_H(K,Y)$
are direct sums of groups from a finite list independent of $Y$.
In particular their torsion exponents are bounded independently
of $Y$. For $k\le3$ the groups are torsion-free for
all $Y$ beyond the explicit threshold in \eqref{cutoff}.
\end{theorem}

The finite list can depend on the shifts. Varying a single common
scale suffices for the following converse phenomenon.

\begin{theorem}\label{realization}
Let $A=\bigoplus_{\lambda=1}^a\Z/r_\lambda\Z$, with $a\ge1$ and
$r_\lambda\ge2$, and fix $K\ge2$. Put $s=\sum_\lambda(3r_\lambda+10)$.
There is a positive integer $D$ divisible by $12$ for which, with
\[
                H_d=Dd\{0,1,2,4\},
\]
the group $\GG_{H_d}(K,Y)$ contains a direct summand isomorphic to
$A^m$ with $m\gg_{A,K}Y/(\log Y)^s$ for almost all $1\le d\le T$.

There is also a fixed set $H_*$, with cardinality depending on $A$,
for which $H_d=dH_*$ gives $m\gg_{A,K}Y/(\log Y)^4$.

In each assertion there exists $c>0$ such that for fixed
$0<\eps<1/6$ and
\[
                  Y^{1/3+\eps}\le T\le c\sqrt Y
\]
the exceptional set has size $o(T)$ as $Y\to\infty$.
All the shifts satisfy \eqref{cong} and $Y$ is at least the threshold
in \eqref{cutoff} for the corresponding set.
\end{theorem}

One can prescribe a least exponent $r$ and find a single prime
in a single coordinate whose class has precisely that order,
as the proof will show. Four is the least number of shifts for
this result within \eqref{cong} and beyond \eqref{cutoff}.
The scale may depend on $Y$. The argument requires no fixed-gap
prime-tuple conjecture.

\subsection*{Related work and proof strategy}
Elliott \cite{Elliott} studied simultaneous representation by products
of rational functions. The tail problem for affine linear forms in
\cite{tail} includes arbitrary distinct integer translates, for which
every positive rational target is soluble on any prescribed infinite
positive tail. The special prefixes for shifts from $\{0,2,6,8\}$
in \cite{prefix} exhibit rank losses from prime constellations and
a finite obstruction of order $24$. We ask which torsion groups can
occur far into a finite interval as the shifts vary.

Section~\ref{reduction} eliminates the small prime coordinates by
an integer recurrence. This leaves relations given by sums along
lines. The polynomial description of zero line sums is a basic tool
of discrete tomography \cite{HT}. Here the positions omitted from
a rectangle impose integer relations on its coefficients. We solve
these equations with values in arbitrary abelian groups, so that the
calculation retains torsion. Sections~\ref{fourcols} and \ref{fourpos}
hold respectively the number of shifts and the number of prime
positions fixed at four. Section~\ref{primes} transfers both
constructions to primes using \cite[Theorem~1.5]{MRSTT}.
Section~\ref{example} gives a numerical instance with a finite
certificate.

\section{Reduction to integer matrices}\label{reduction}

For shifts as in \eqref{cong} define
\begin{equation}\label{cutoff}
 \begin{aligned}
 E_-&=\sum_{m=1}^k h_m/m, &E_+&=\sum_{m=1}^k h_{k+1-m}/m,\\
 L&=K+E_-, &R&=E_+-E_-+1,\\
 Y_0&=k\max\{(L+R)(L+2R),\,K+h_k+k\}.&&
 \end{aligned}
\end{equation}
All these numbers are integers.

\begin{proposition}\label{delete}
If $Y\ge Y_0$, every $U_n$ with $K\le n\le Y$ has trivial class.
So does every $e_{i,p}$ with $kp\le Y+h_i$.
A presentation for $\GG_H(K,Y)$ has the remaining $e_{i,p}$ as
generators and the relations
\begin{equation}\label{lines}
        \sum_{\substack{(i,p)\ \mathrm{remaining}\\mp-h_i=j}}
                  e_{i,p}=0
        \qquad(1\le m<k,\ K\le j\le Y).
\end{equation}
\end{proposition}

\begin{proof}
For $1\le t\le Y+h_i$ denote the class of the vector with $t$ in
coordinate $i$ and ones elsewhere by $F_i(t)$. Each $F_i$ is
completely additive on products in its domain. By construction
$\sum_i F_i(n+h_i)=c$ is independent of $n$ in $[K,Y]$. With $T$
denoting forward shift of the argument, taking $n=mx$ gives
\[
       \sum_i T^{h_i/m} F_i(x)=c-\sum_i F_i(m)
              \qquad(K\le x\le\lfloor Y/m\rfloor,\ 1\le m\le k).
\]
Apply $T-1$ to each equation. Set
\[
       B(T)=(T^{h_i/m})_{m,i},\qquad
       P(T)=(T-1)T^{-E_-}\det B(T).
\]
The strict rearrangement inequality gives unique terms of lowest and
highest degree in the determinant, with degrees $E_-$ and $E_+$.
Thus $P$ has degree $R$ and both its constant and its leading
coefficient are units in $\Z$.

We check the interval on which the adjugate gives a recurrence for
$F_i$. For $L+R\le t\le (Y+h_i)/k$ put $x=t-E_+-1\ge K$. Every
exponent $a$ in the cofactor for row $m$ and column $i$ satisfies
$a+h_i/m\le E_+$, by completing the corresponding permutation.
Consequently
\[
              x+a+1\le t-h_i/m\le Y/m .
\]
Both terms of each difference are available. The adjugate identity
therefore gives $P(T)F_i(t-R)=0$. This covers every consecutive
block of $R+1$ terms in $[L,\lfloor(Y+h_i)/k\rfloor]$.

Extend this segment by the recurrence in both directions to a
sequence $f_i$ on $\Z$. For $1\le a\le L+R$ put
\[
                  v(n)=f_i(an)-f_i(n)-F_i(a).
\]
If $S\in\mathrm{GL}_R(\Z)$ is the companion matrix advancing $f_i$
by one place, $v$ is obtained by an integer linear map from an
orbit of $\operatorname{diag}(S^a,S,1)$. By Cayley--Hamilton it
satisfies a two-sided recurrence of order $2R+1$ with unit end
coefficients. For $L\le n\le L+2R$ we have $an\le Y/k$, so complete
additivity gives $2R+1$ consecutive zeros. Hence $v(0)=0$, giving
$F_i(a)=0$. Thus the initial $R$ values on the segment vanish.
The recurrence gives $F_i(t)=0$ for all $1\le t\le(Y+h_i)/k$.
The row at $K$ gives $c=0$.

A remaining prime $p$ in column $i$ satisfies $p>k$ and $p-h_i\ge K$.
When it occurs, $j+h_i=mp$ for some $1\le m<k$, so it occurs to
exponent one and is the only remaining prime in that entry.
If $mp-h_i=m'q-h_l$, divisibility by $m,m'$ of $h_i-h_l$ gives
$m\mid m'q$ and $m'\mid mp$. Since $p,q>k$, we obtain $m=m'$.
Every nonempty row therefore has just one multiplier. Adding the
already trivial row at $K$ to the original row differences and
deleting the generators proved zero gives exactly \eqref{lines}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fixed}]
Join prime positions whenever a relation involves both, grouping
all coordinates at the same prime together. An edge has length at
most $a=h_k-h_1$, since $q-p=(h_l-h_i)/m$. For every integer
$v\ge1$ the $a$ consecutive integers $v(a+1)!+2,\ldots,v(a+1)!+a+1$
are composite. No edge crosses this gap. Thus each component has
bounded size for fixed $H$ and gives a presentation from a finite
list of zero-one matrices. The components give a direct sum. The
finitely many $Y<Y_0$ can be added to the list.

For $k\le3$ change the sign of the relations with multiplier two.
Each column of the relation matrix has at most one $+1$ and at
most one $-1$. Every square minor has determinant $0$ or $\pm1$,
by expanding at a column with at most one nonzero entry or, if
there is none, summing the rows. The Smith normal form gives the
torsion assertion.
\end{proof}

\subsection{A finite line-sum problem}
For finite integer sets $P,H$ and a positive integer $t$, define
\begin{equation}\label{linegroup}
 \LL_t(P,H)=\Z^{P\times H}\Big/
  \left\langle\sum_{\substack{u\in P,\,h\in H\\m u-h=j}}e_{u,h}
                    :1\le m\le t,\ j\in\Z\right\rangle .
\end{equation}
Translation of either set and simultaneous dilation by a common
positive integer merely relabel the rows in each direction.
In \eqref{lines} a group of primes well inside
$(Y/(t+1),Y/t]$ yields exactly these $t$ directions if $t<k$.
We must also keep outside primes from sharing these rows. This
will be done in Section~\ref{primes}.

Let $G$ be any abelian group.
The images $f_{u,h}\in G$ of the generators under a homomorphism to
$G$ must have zero sums along all the indicated lines, and this
condition suffices. Every change of variables below uses integer
linear combinations and is reversible on the solution sets. Thus
if the solutions are specified by $b$ free elements and one element
killed by $r$, the group is $\Z^b\oplus\Z/r\Z$. Indeed taking the
generators themselves for the images gives the expressing relations
in the quotient, and choosing the standard parameters in the direct
sum gives the inverse map. We use finite Laurent polynomials with
coefficients in $G$, a module over $\Z[z,z^{-1}]$. Multiplication
by a polynomial with lowest coefficient $\pm1$ is injective by
inspection of the lowest nonzero term.

\section{Four shifts in a fixed ratio}\label{fourcols}

Set $H=\{0,6,12,24\}$. For $r\ge2$ put
\begin{equation}\label{points}
 \begin{split}
 n&=r-1,\qquad B=4n+13,\qquad
 J=\{3\}\cup\{11+4i:0\le i<n\},\\
 P_r&=\{B-j:0\le j\le B,\ j\notin J\}.
 \end{split}
\end{equation}
There are $3r+10$ positions.

\begin{theorem}\label{four}
With these sets
\[
       \LL_3(P_r,H)\ \simeq\ \Z^{\max(n-2,0)}\oplus\Z/r\Z .
\]
The image of $e_{B,24}$ generates the cyclic summand.
\end{theorem}

\begin{proof}
For $a=0,1,2,4$ let $F_a(z)=\sum_{v\in P_r}f_{v,6a}z^{B-v}$.
The equations along $mv-6a=j$ say precisely that
\[
    F(X)=F_0+F_1X+F_2X^2+F_4X^4
\]
vanishes at $X=z^{6/m}$ for $m=1,2,3$, by grouping powers of
$z$ after substitution. Divide successively by $X-z^s$ for
$s=2,3,6$. This is valid in our module because the divisors are
monic and each difference $z^s-z^{s'}$ acts injectively.
The vanishing cubic coefficient gives
\[
      F(X)=u(z)(X+z^2+z^3+z^6)(X-z^2)(X-z^3)(X-z^6).
\]
Consequently
\begin{equation}\label{expand}
\begin{aligned}
 F_4&=u,\\
 -F_0&=(z^{13}+z^{14}+z^{17})u,\\
 -F_2&=(z^4+z^5+z^6+z^8+z^9+z^{12})u,\\
 F_1&=(z^7+z^8+z^{10}+2z^{11}+z^{12}+z^{14}+z^{15})u .
\end{aligned}
\end{equation}
The first two equations force $u$ to be supported in $[0,4n-4]$.
Conversely this bound places all four polynomials in $[0,B]$.
Only the omissions at $J$ remain to be enforced.

Write $x_i,a_i,b_i,c_i$ for the coefficients of $u$ at
$4i,4i+1,4i+2,4i+3$, respectively. The $x_i$ have range
$0\le i<n$, the others $0\le i\le n-2$. Extend by zero everywhere
else. Degree three requires $c_0=0$. At degree $11+4i$,
$0\le i<n$, the four equations in the order of \eqref{expand} are
\begin{align*}
 c_{i+2}&=0,\\
 b_{i-1}+a_{i-1}+b_{i-2}&=0,\\
 c_{i+1}+b_{i+1}+a_{i+1}+c_i+b_i+c_{i-1}&=0,\\
 x_{i+1}+c_i+a_i+2x_i+c_{i-1}+a_{i-1}+x_{i-1}&=0 .
\end{align*}
The second gives $a_j=-b_j-b_{j-1}$ on $0\le j\le n-2$.
For $n\ge3$ the third at $i=0$ then gives $c_1=0$, which already
holds for smaller $n$. Thus all $c_i$ vanish. For $n\ge2$ the third
equation at $i=n-2$ gives $b_{n-2}=0$. The formula for $a_j$ now
holds for every integer $j$ and the first three equations are
exhausted. On writing $y_i=x_i-b_{i-1}$ the last becomes
\[
 y_{i+1}+2y_i+y_{i-1}=0\quad(0\le i<n),\qquad y_{-1}=y_n=0 .
\]
Hence $y_i=(-1)^i(i+1)g$ for $0\le i<n$, with $g=y_0=f_{B,24}$
subject only to $(n+1)g=0$. The free parameters are
$b_0,\ldots,b_{n-3}$. This calculation also covers $n=1$, when the
only condition is $2x_0=0$.
\end{proof}

For $r=3$, for instance, the missing degrees are $3,11,15$.
The polynomial $u=x_0+x_1z^4$ satisfies
$2x_0+x_1=x_0+2x_1=0$, so the order three is visible already in
a two-by-two determinant.

\subsection{Removing the free part}
\begin{proposition}\label{pure}
There is a subset $P'_r\subseteq P_r$ containing $B$ for which
$\LL_3(P'_r,H)$ is cyclic of order $r$, generated by $e_{B,24}$.
Consequently for the same $H$ every finite abelian group occurs
as $\LL_3(P,H)$ for some finite $P$.
\end{proposition}

\begin{proof}
For $n\le2$ take $P'_r=P_r$. Otherwise put $N=n-2$,
$t=6\lfloor N/6\rfloor$ and $\rho=N-t$. Remove $B-4i-1$
for each index $i$ in the following list.
\begin{enumerate}
\item Take $0$ for $\rho\in\{0,1,3\}$, and $1$ otherwise.
\item Include $6j,6j+1$ for $1\le j\le t/6$.
\item Include $t+6$ if $\rho\ge3$, and additionally $t+9$ if $\rho=5$.
\end{enumerate}
The new omissions are distinct from the old ones by reduction
modulo four, and all selected indices satisfy $0\le i\le n+2$.

Put $A_j=(-1)^j b_j$, $d_j=A_j-A_{j-1}$. The free parameters now
correspond bijectively, by partial summation, to
$d_0,\ldots,d_N$ with $\sum_{j=0}^N d_j=0$, extended by zero.
At degree $4i+1$ the coefficient of $F_1$ vanishes identically.
Those of $F_4,F_0,F_2$ are respectively
\begin{align*}
 &-b_i-b_{i-1},\\
 &-y_{i-3}-y_{i-4}-b_{i-4}-b_{i-5},\\
 &-y_{i-1}-y_{i-2}+b_{i-1}+b_{i-2}+b_{i-3}+b_{i-4}.
\end{align*}
Using $y_j+y_{j-1}=(-1)^jg$ for $0\le j\le n$, including $j=n$
by $(n+1)g=0$, these omissions impose precisely
\begin{equation}\label{dterms}
 d_i=0,\qquad d_{i-4}=\ind_{i\ge3}g,\qquad
 d_{i-1}+d_{i-3}=\ind_{1\le i\le n+1}g .
\end{equation}
At $i=n+1$ the term $y_{n-1}$ still contributes.

Each pair $6j,6j+1$ fixes the six entries
$(d_{6j-4},\ldots,d_{6j+1})=(g,g,g,0,0,0)$.
In fact the second equation in \eqref{dterms} fixes the first two,
the first equation fixes the last two and the third determines the
middle pair. A last zero outside the range is harmless. For the
unpaired indices the same equations give the following table, in
which the star denotes an undetermined entry.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$\rho$ & $(d_0,d_1)$ & Extra indices above $t+1$ &
$(d_{t+2},\ldots,d_N)$\\\midrule
0 & $(0,*)$ & & \\
1 & $(0,*)$ & & \\
2 & $(g,0)$ & & $(*)$\\
3 & $(0,*)$ & $t+6$ & $(g,g)$\\
4 & $(g,0)$ & $t+6$ & $(g,g,*)$\\
5 & $(g,0)$ & $t+6,t+9$ & $(g,0,*,g)$\\
\bottomrule
\end{tabular}
\end{center}
For instance, in the last row $i=t+6$ gives $d_{t+2}=g$ and
$d_{t+5}+d_{t+3}=g$, while $i=t+9$ forces $d_{t+5}=g$.
In every case the zero sum fixes the star uniquely for each $g$
killed by $r$. The resulting group is cyclic as asserted.

For a direct sum take a union of translated sets $P'_r$, separated
from one another by distances greater than $24$. Each relation is
then internal to a single set, since a shared line would require
$m|v-v'|=|h-h'|\le24$. This proves the final assertion.
\end{proof}

\section{Four prime positions}\label{fourpos}

The cost of requiring many primes in one configuration is a high
power of the logarithm in the denominator of the count. We can
interchange the roles of the two sets in the design problem and
keep the number of primes at four.

\begin{proposition}\label{fourprime}
Given a nontrivial finite abelian group $A$, there exist sets $P,H$
of nonnegative integers with $|P|=4$ and $|H|\ge4$ such that
$\LL_3(P,H)\simeq A$. For $|P|\le3$ the group $\LL_3(P,H)$ is zero.
\end{proposition}
\begin{proof}
Choose an even $b\ge2$ at least as large as every $r_\lambda$ in
Theorem~\ref{realization}. Write $l=b+1$, $B=3l+6b-2$, and take
\[
       P=\{p_0,p_1,p_2,p_3\}=\{0,l,l+b,l+2b\}.
\]
For a solution with values in $G$ set
$F_i=\sum_{h\in H} f_{p_i,h} z^h$. The equations are $MF=0$
with $M=(z^{-mp_i})_{1\le m\le3,\,0\le i\le3}$.
For any three positions $x<y<w$ the corresponding minor is
\[
 z^{-x-2y-3w}(1-z^{y-x})(1-z^{w-x})(1-z^{w-y}).
\]
It acts injectively on finite Laurent polynomials with values in $G$.
For three or fewer positions the first $|P|$ rows have determinant
of the same Vandermonde type. Applying the adjugate proves the
vanishing assertion.

Write $[a]=1+z+\cdots+z^{a-1}$. For our four positions divide the
alternating maximal minors by their common factor
$z^{-6l-8b}(1-z^b)(1-z)^2$. This gives
\begin{equation}\label{cofactor}
\begin{aligned}
 C_0&=[b][2b], & C_1&=-z^l[l+b][l+2b],\\
 C_2&=z^{l+2b}[l][l+2b](1+z^b), &
 C_3&=-z^{l+5b}[l][l+b].
\end{aligned}
\end{equation}
We have $MC=0$. Conversely, for every solution $F$, the adjugate
identity applied to any three columns, followed by cancellation of
the common factor, gives $C_iF_j=C_jF_i$.

The polynomials $C_0,C_1$ generate the unit ideal over
$\Z[z,z^{-1}]$. Indeed both $b$ and $2b$ are coprime to each of
$2b+1,3b+1$ because $b$ is even. For coprime $a,c$ the identity
$[a]-[c]=z^c[a-c]$ for $a>c$ realizes the Euclidean algorithm.
Pairwise comaximality across the two products gives the assertion.
If $UC_0+VC_1=1$, then $F_i=C_i u$ with $u=UF_0+VF_1$.

First allow all $h\in[0,B]\cap\Z$. The constant coefficient of
$C_0$ is one, and $C_3$ has leading term $-z^B$, so $u$ must be
constant. Conversely any constant in $G$ is possible, since each
$C_i$ has support in $[0,B]$. Removing $h=r-1$ for $2\le r\le b$
now imposes exactly $ru=0$. At this degree the four coefficients
in \eqref{cofactor} are $(r,0,0,0)$. We obtain a cyclic group of
order $r$ with generator $e_{0,0}$. For all $r_\lambda$ use the
same $P$ and translate the resulting shift sets to start at
$(\lambda-1)(B+3\max P+1)$. No line of the three directions can
meet two such sets, so their union gives precisely $A$.
\end{proof}

\section{Realization by primes}\label{primes}

We give the arithmetic argument for both designs together. For a
finite set $F$ of distinct integers write
\[
 \SSS(F)=\prod_p\left(1-\frac{|F\bmod p|}{p}\right)
                 \left(1-\frac1p\right)^{-|F|}.
\]
Here $|F\bmod p|$ counts occupied residue classes.

\begin{lemma}\label{isolate}
Let $P,H$ be fixed finite nonempty sets of nonnegative integers with
$\min P=0$, $s_0=|P|$ and $k=|H|\ge4$. Fix $K\ge2$. There is a
multiple $W$ of $D_k$ such that for almost all $d\le T$ in the
range of Theorem~\ref{realization}, $\GG_{WdH}(K,Y)$ contains
a direct sum of $\gg_{P,H,K}Y/(\log Y)^{s_0}$ copies of
$\LL_3(P,H)$ as a direct summand.
\end{lemma}

\begin{proof}
For the unscaled configuration form the finite set of possible
outside neighbours
\[
 E=\{u+(h'-h)/m:u\in P,\ h,h'\in H,\ m=1,2,3\}\setminus P .
\]
Choose $W$ so that $W(P\cup E)$ consists of integers divisible by
all primes at most $s_0+1$, and $D_k\mid W$. Fixed $K,H,W$ give
$Y_0(WdH,K)\ll_{K,H,W}d^2$ by \eqref{cutoff}, so we can choose the
constant $c$ in the upper bound for $T$ to ensure $Y\ge Y_0$.

Consider the finitely many sets $F=WP$ and
$F=W(P\cup\{e\})$ for $e\in E$. All $dF$ are admissible, since
small primes see one residue and larger primes exceed the set size.
For these fixed $F$ we have uniformly in $d$
\begin{equation}\label{sing}
             1\ll_F\SSS(dF)\ll_F
                  \big(1+\log\log(3d)\big)^{O_F(1)} .
\end{equation}
Indeed, at primes not dividing $d$ the factors are unchanged. Those
dividing $d$ increase by a ratio at most $1+O_F(1/p)$ outside a
fixed finite set. The product bound follows from Mertens' estimate,
or by splitting at $\log(3d)$ and bounding the number of larger
prime factors by $\log(3d)/\log 2$.

For each such $F$ and fixed $\alpha=0.27$, $\beta=0.31$,
Theorem~1.5 of \cite{MRSTT} and the observation after its equation
(1.11) give, for all but $o(T)$ integers $1\le d\le T$,
\begin{equation}\label{mr}
 \sum_{\alpha Y<p_0\le\beta Y}
       \prod_{f\in F}\Lambda(p_0+df)
       =(\beta-\alpha+o(1))\SSS(dF)Y ,
\end{equation}
where $p_0$ here ranges over \emph{integers} and $\Lambda$ is the
von Mangoldt function. To be precise, the cited theorem permits
arbitrary fixed distinct integral coefficients. Translate them by
$-\min F$ and apply the theorem at both endpoints with $\eps/2$.
For large $Y$ the interval for $T$ satisfies its hypotheses at
both endpoints. Translating the summation variable back costs
$O_F(d(\log Y)^{|F|})$. Intersecting the finitely many good sets
of parameters still loses only $o(T)$ integers.

Terms with a prime power of exponent at least two contribute
$O_F(\sqrt Y(\log Y)^{|F|+1})$. The arguments lie between fixed
positive multiples of $Y$, so dividing by $(\log Y)^{|F|}$ converts
\eqref{mr} into the prime count with relative error $o(1)$.
By \eqref{sing}, each additional neighbour reduces the count by
a factor $O_F((1+\log\log Y)^{O_F(1)}/\log Y)=o(1)$.
There remain $\gg_{P,H,K}Y/(\log Y)^{s_0}$ choices of $p_0$
for which all $p_0+WdP$ are prime and none of $p_0+WdE$ are prime.
Here $p_0$ is prime because $0\in P$.

Each selected prime $p$ has
$K\le mp-Wdh\le Y$ for $m=1,2,3$ and $4p-Wdh>Y$, uniformly in
$h\in H$ for large $Y$. All its columns remain after
Proposition~\ref{delete}. If a relation meets the selected block
and also involves a prime $q$ outside it, the multiplier is the
same for both and $q=p+Wd(h'-h)/m\in p_0+WdE$. This is impossible.
Thus the indicated coordinates split off, and their presentation
is \eqref{linegroup} after translation and dilation. Each selected
set of prime positions intersects at most $|P-P|$ possible such
translates, counting itself. Greedy selection gives the asserted
number of disjoint copies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{realization}]
In Proposition~\ref{pure} the union of translates can be made to
start at zero and has size at most $s$. Apply Lemma~\ref{isolate}
to this union and $H=\{0,6,12,24\}$. Taking $D=6W$ gives the first
assertion. In particular the generator at the translated position
$B$ in the last column for a cyclic block is represented by a
single prime. Proposition~\ref{fourprime} and the same lemma give
the second assertion with $H_*=WH$ for the set there.
\end{proof}

\section{An explicit failure of saturation}\label{example}

The preceding argument uses averaging to produce prime positions.
We finish with a finite example for which all primality and isolation
checks are small. Put
\[
 \begin{aligned}
 K&=2,\quad D=2520,\quad H=D(\{0,\ldots,10\}\setminus\{5\}),\\
 p&=12\,000\,353\,401,\qquad Y=54\,001\,590\,304.
 \end{aligned}
\]
\begin{proposition}\label{num}
The vector $v=(p,1,\ldots,1)$ has order two modulo
$\Gamma_H(K,Y)$ and its class generates a direct summand.
\end{proposition}
\begin{proof}
Here $E_-=19446$, $E_+=54364$, $L=19448$, $R=34919$ and
$Y_0=48\,542\,119\,620$. The five numbers $p+iD$, $0\le i\le4$,
are prime. All fifty coordinates at these primes occur with
multipliers precisely $1,2,3,4$. Call their set $V$.

We detail the finite check that the projection to $V$ splits. For a
coordinate $(q,h)$ and an allowed multiplier $m$ the other entries
in its row are obtained by testing each $h'\in H$ and retaining
\[
 q'=q+(h'-h)/m\quad\text{if integral, prime and }
                     (Y+h')/10<q'\le Y+h'.
\]
This uses the equality of multipliers in Proposition~\ref{delete}.
It gives $84$ distinct row labels touching $V$. To certify the
vanishing of all outside entries in these rows, mark an outside
coordinate as zero whenever one of its rows has all its other
entries already marked zero. Each such step is justified by one
of \eqref{lines}. The accompanying \texttt{anc/check.py} generates
and replays a list of $122$ such steps. It tests $203$ distinct
candidate integers by trial division with upper bound $109546$,
and verifies that every outside entry in the $84$ rows is marked.
The ordered certificate is included in \texttt{anc/check.txt}.
Adding the relations that these marked coordinates vanish
does not change the group. All the relations touching $V$ are then
internal to it.

After scaling, the resulting direct summand is
$\LL_4(\{0,\ldots,4\},\{0,\ldots,10\}\setminus\{5\})$.
A group-valued solution has polynomial
$F(X,z)=\sum f_{i,j}X^iz^j$ vanishing at $X=z^{-m}$
for $1\le m\le4$. Division as in Theorem~\ref{four} gives
\[
                   F(X,z)=g(z)\prod_{m=1}^4(1-Xz^m).
\]
The constant and leading coefficients in $X$ force $g$ to be
constant, as the leading coefficient is $z^{10}g(z)$.
The missing degree five in $z$ imposes $2g=0$, since exactly
$\{1,4\}$ and $\{2,3\}$ sum to five among subsets of
$\{1,2,3,4\}$. This describes a cyclic group of order two,
generated by the coordinate $(0,0)$ corresponding to $v$.
\end{proof}

\subsection*{Computational supplement}
The script \texttt{anc/check\_thresholds.py} verifies both lists
and the valuation differences in the opening example. Its output
is in \texttt{anc/check\_thresholds.txt}. Both scripts use the
Python standard library. The script \texttt{anc/check.py} also constructs the full
three-direction matrices of Theorem~\ref{four} and
Proposition~\ref{pure} for selected orders. These calculations
check the presentations and the marked generators. The general
proofs of the two results are independent of these computations.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on simultaneous product representations and the arithmetic of shifted integers in the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the construction and verification of examples, and preparation of the English manuscript. This included the two thresholds for shifts 0 and 96, checks of the integer matrices and the finite certificate for the ten shifts. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}